\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\usepackage{tikz}
\newcommand{\SLtwo}{\mathrm{SL}(2,\C)}
\newcommand{\SUtwo}{\mathrm{SU}(2)}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\title[Cohomology and invariant functions]{Cohomology and invariant functions\\ for affine actions on representations of $\SLtwo$}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
Let $V$ be a finite-dimensional representation of $\mathrm{SL}(2,\mathbb C)$ without trivial summands, and let a group $\Gamma$ act on $V$ by affine maps $x\mapsto\rho(\gamma)x+b(\gamma)$, where $\rho(\Gamma)\subset\mathrm{SL}(2,\mathbb C)$ is unbounded and Zariski dense.
We show that every $\Gamma$-invariant plurisubharmonic or holomorphic function $f$ on $V$ is governed by the cohomology class $[b]\in H^1(\Gamma,V)$ of the translation part.
The function $f$ factors through the largest quotient representation $V\to Y$ for which the image of $[b]$ in $H^1(\Gamma,Y)$ vanishes.
In particular, $f$ is constant if $Y=0$.
The proof is based on a growth estimate for plurisubharmonic functions along words in a Zariski dense subgroup of $\mathrm{SL}(2,\mathbb C)\ltimes V$.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
A polynomial invariant under a group of matrices is also invariant under its Zariski closure.
To what extent does this hold for holomorphic functions?
Barth and Otte \cite{BO} proved that a Zariski dense subgroup of a reductive complex linear algebraic group has only constant invariant holomorphic functions.
This fails for the subgroup $\Z\subset\C$, which preserves $e^{2\pi iz}$.
Winkelmann \cite[\S10.1]{Win} asked whether, for a connected complex linear algebraic group $G$, constancy for all Zariski dense subgroups is equivalent to $G/[G,G]$ being reductive.
He proved the equivalence when $G$ is solvable, and when a maximal semisimple subgroup acts on the Lie algebra of the unipotent radical without zero weight.
The second condition fails for $\SLtwo\ltimes V$ as soon as the representation $V$ has an irreducible summand of odd dimension.
He left open the adjoint case, in which Margulis's example gives a Zariski dense subgroup without semisimple elements \cite[p.~194]{Win}, and the author settled it in \cite[Theorem~1.2]{Adachi}.

We answer the question affirmatively for $\SLtwo\ltimes V$ with any finite-dimensional algebraic representation $V$.
Our main result concerns functions on $V$ itself, on which the group acts by affine maps.
There, we assume only that the projection of the subgroup to $\SLtwo$ is Zariski dense, and the cohomology class of the translation part determines the invariant functions.

\subsection{Results}\label{subsec:results}
Let $V$ be a finite-dimensional algebraic representation of $\SLtwo$ over $\C$.
The semidirect product $G_V=\SLtwo\ltimes V$ acts on $V$ by $(s,z)\cdot x=sx+z$.
We write the elements of a subgroup $\Gamma\subset G_V$ as $\gamma=(\rho(\gamma),b(\gamma))$.
The translation part $b\colon\Gamma\to V$ is a cocycle for the linear action through $\rho$.
For a quotient representation $V\to W$, the image of $[b]\in H^1(\Gamma,V)$ in $H^1(\Gamma,W)$ vanishes exactly when the affine action of $\Gamma$ on $W$ has a fixed point $q$.
Every $\SLtwo$-invariant function $F$ on $W$ then gives a $\Gamma$-invariant function $x\mapsto F(\pi(x)-q)$ on $V$, where $\pi\colon V\to W$ is the projection.
Our main result is that there are no others.
We include the constant $-\infty$ among plurisubharmonic functions.

\begin{theorem}\label{thm:main}
Suppose that $V$ has no trivial summand and that $\rho(\Gamma)$ is Zariski dense in $\SLtwo$.
Let $\pi\colon V\to Y$ be the largest quotient representation for which the image of $[b]$ in $H^1(\Gamma,Y)$ vanishes, and let $q\in Y$ be a fixed point of $\Gamma$.
\begin{enumerate}
\item\label{it:main-entire}
Every $\Gamma$-invariant entire function on $V$ has the form $F(\pi(x)-q)$ with an $\SLtwo$-invariant entire function $F$ on $Y$.
\item\label{it:main-psh}
If $\rho(\Gamma)$ is unbounded, the same holds for plurisubharmonic functions, with $F$ plurisubharmonic.
\end{enumerate}
In both cases, the invariant functions are all constant if and only if $Y=0$ or $Y$ is the standard representation $\C^2$.
\end{theorem}

In particular, a $\Gamma$-invariant entire function on $V$ is invariant under the Zariski closure of $\Gamma$ in $G_V$, as a polynomial would be.
For example, let $V$ be a sum of $m$ copies of the adjoint representation.
Then $Y=0$ exactly when the $m$ components of $b$ have linearly independent classes in the first cohomology of the adjoint representation.

On the group, we obtain the following answer to the question of Winkelmann.

\begin{theorem}\label{thm:winkelmann}
Let $V$ be a finite-dimensional algebraic representation of $\SLtwo$.
The quotient $G_V/[G_V,G_V]$ is reductive if and only if, for every Zariski dense subgroup $\Gamma\subset G_V$, every holomorphic function on $G_V$ invariant under left translation by $\Gamma$ is constant.
Both properties hold exactly when $V$ has no trivial summand.
\end{theorem}

When the projection is unbounded, both theorems rest on a growth estimate (\cref{thm:words}).
If also $\Gamma$ is Zariski dense in $G_V$, there is a finite set $A\subset\Gamma$ such that the products of at most $k$ elements of $A$ applied to a fixed ball control every plurisubharmonic function on a ball of radius exponential in $k$.
An invariant plurisubharmonic function is therefore bounded above, hence constant.
In \cref{thm:main}, $\Gamma$ need not be Zariski dense in $G_V$, and we apply the estimate to its commutator subgroup on a complement of $Y$.

\Cref{sec:classes} also treats trivial summands and, for relatively compact projections, plurisubharmonic functions.
For $\Gamma$ Zariski dense in $G_V$, \cref{sec:degree} determines the least target dimension, over all $V$, of an equivariant holomorphic map of given degree.

\subsection{Relation to earlier work}\label{subsec:earlier}
\emph{Functions on the group.}
Winkelmann's theorem \cite[Theorem~10.4.1 and Example~10.4.2]{Win} applies to $G_V$ when every highest weight in $V$ is odd, and the adjoint representation is treated in \cite[Theorem~1.2]{Adachi}.
\Cref{thm:winkelmann} covers the remaining $V$.
For semisimple groups, Berteloot and Oeljeklaus \cite{BOe} excluded strictly plurisubharmonic functions invariant under an infinite discrete subgroup, and Winkelmann \cite[Proposition~3.7.2]{Win} proved that every plurisubharmonic function invariant under a discrete Zariski dense subgroup is constant.
He extended this to perfect groups whose generic element is semisimple \cite[Remark~3.7.4]{Win}.
Our results replace discreteness by an unbounded projection.
Some condition is needed, since the Zariski dense subgroup $\SUtwo$ of $\SLtwo$ preserves the plurisubharmonic function $s\mapsto\sum_{i,j}|s_{ij}|^2$.

\emph{Affine actions.}
For a single adjoint representation, constancy in \cref{thm:main} is known \cite[Theorem~7.1 and Corollary~7.9]{Adachi}.
The proof there uses holomorphic curves built from binary quadratics and does not extend directly to other representations, which are the subject of \cite[Question~9.6]{Adachi}.
Our estimate uses instead a chart defined by the negative weight spaces, which is available for every $V$.
We do not treat projections that are not Zariski dense.
In the geometry of affine manifolds, the class $[b]$ is known as the radiance obstruction, the obstruction to a fixed point \cite{GH}.
Here, its images in the quotients of $V$ determine the invariant functions.

\subsection{Outline}\label{subsec:outline}
\Cref{sec:words} proves the growth estimate.
\Cref{sec:actions} passes to holomorphic actions and finite-dimensional spaces of functions, and proves \cref{thm:winkelmann}.
\Cref{sec:classes} proves \cref{thm:main} and its extension to all $V$ and all Zariski dense projections.
\Cref{sec:degree} finds the least dimension of the target of an equivariant map of given degree.

\subsection{Notation}\label{subsec:notation}
A bar denotes ordinary closure and Zariski closures are over $\C$.
We identify both factors of $G_V$ with subgroups, with multiplication $(s,z)(s',z')=(ss',z+sz')$.
We put $V_p=\Sym^p\C^2$ for $p\ge1$.
The $V_p$ and the trivial representation are the irreducible algebraic representations of $\SLtwo$, and every algebraic representation is completely reducible \cite[Example~22.33 and Corollary~22.43]{Mil}.
We use the determinant pairing on $\C^2$ to identify $V_p$ with binary forms of degree $p$.

\subsection{AI disclosure}\label{subsec:ai}
The proofs of the main results were found with GPT-6.3 Astra.
The text, the comparison with the literature and the review of the manuscript were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research, chose the problem and the standards for publication, and edited the manuscript.
The author is responsible for the submission.
\section{Positive words on the group}\label{sec:words}
We bound plurisubharmonic functions on large balls of $G_V$ by their values on the translates of a fixed ball under short words.
For $R\ge1$, put
\[
 B(R)=\{(s,z)\in G_V\mid \|s\|\le R,\ \|z\|\le R\},
\]
using the Euclidean operator norm on matrices and any fixed norm on $V$.
For $A\subset G_V$, the \emph{positive words} $A^{\le k}$ are products of at most $k$ letters from $A$, including the empty word.
We adjoin no inverses.
Polynomial hulls in $G_V$ use the matrix and translation coordinates.

\begin{theorem}[Positive words]\label{thm:words}
Suppose $V^{\SLtwo}=0$ and $\Gamma$ is a Zariski dense subsemigroup
of $G_V$ with unbounded projection to $\SLtwo$. There exist a finite
$A\subset\Gamma$ and constants $c>0$, $C>1$ such that for every sufficiently
large integer $k$ and every plurisubharmonic function $u$ on $G_V$,
\begin{equation}\label{eq:words}
 \sup_{B(e^{ck})}u\ \le\ \sup_{A^{\le k} B(C)}u .
\end{equation}
In particular, the polynomial hull of $A^{\le k}B(C)$ in $G_V$ contains
$B(e^{ck})$.
\end{theorem}

The main difficulty is choosing one finite set of letters for all plurisubharmonic functions.
We choose finitely many contractions on a ball in a chart of a homogeneous space.
A plurisubharmonic function on the ball with poles on their limit set must be identically $-\infty$.
This pole condition gives a uniform negative bound on compact subsets for nonpositive plurisubharmonic functions bounded above by $-1$ on the limit set.
Over the limit set, positive words of length at most $k$ applied to a ball of polynomial radius cover diagonal annuli of exponential radius.
We extend the pole condition to a group chart.
At each base point there, take the supremum of the outer radii for which the diagonal annulus stays in a fixed strict sublevel set.
Its negative logarithm is plurisubharmonic, so the uniform bound applies.
A strip argument and factorization then give \eqref{eq:words}.
The exponential scale is optimal.
Indeed, if $C_0\ge1$ bounds the matrix norms of the letters, then $|s_{11}|\le CC_0^k$ on the hull by submultiplicativity, whereas $\sup_{B(R)} |s_{11}|=R$.

\begin{proof}[Proof of \cref{thm:words}]
We choose the letters to act as contractions in a chart of a homogeneous space.
Their limit set gives the estimate first along the diagonal subgroup and then on balls in $G_V$.

\emph{Contracting coordinates.}
Write $a(r)=\operatorname{diag}(r^{-1},r)$ for $r\in\C^*$ and $V[\ell]$ for the space on which $a(r)$ acts by $r^\ell$.
We may conjugate $\Gamma$ in $G_V$.
A fixed conjugation and its inverse are polynomial, so they carry $B(R)$ into $B(C_1R^{C_1})$ for some $C_1$ and every $R\ge1$.
It suffices to decrease $c$ and increase $C$ on returning to the original coordinates.

We adapt the trace argument of \cite[Lemma~7.2]{Adachi} to a semigroup.
Choose projected matrices $s_j$ with $\|s_j\|\to\infty$ and $s_j/\|s_j\|\to s_\infty\ne0$.
Some projected $s$ satisfies $\mathrm{tr}(s s_\infty)\ne0$ by Zariski density, since $\SLtwo$ spans the matrix algebra.
Thus $|\mathrm{tr}(ss_j)|>2$ eventually.
The eigenvalues of such an $ss_j$ have different moduli.
Conjugate this matrix to $a(\lambda)$ with $|\lambda|>1$.
Since $1-a(\lambda)$ is invertible on each nonzero weight space, a change of origin removes the displacement of the lift there.
We obtain $\gamma=(a(\lambda),z_0)$ with $z_0\in V[0]$.
Using second countability, replace $\Gamma$ by a countable subsemigroup dense in it in the ordinary topology and containing $\gamma$.
It is still Zariski dense with unbounded projection, and we can enumerate its elements.

Write $V_-$ for the sum of the strictly negative weight spaces and $V_{\ge0}$ for its complementary sum.
The lower unipotents raise weights and the upper ones lower them, as conjugation by $a(r)$ scales their parameters by $r^2$ and $r^{-2}$.
Thus the lower triangular subgroup preserves $V_{\ge0}$ and the upper one preserves $V_-$.
Set
\[
\begin{gathered}
P=\lbrace\text{lower triangular matrices in }\SLtwo\rbrace\ltimes V_{\ge0},\qquad
Z=\C\times V_-,\\
\xi=(t,x)\longleftrightarrow n_\xi=(h_t,h_t x),\qquad h_t=\begin{pmatrix}1&t\\0&1\end{pmatrix}.
\end{gathered}
\]
Multiplication $(\xi,p)\mapsto n_\xi p$ identifies $Z\times P$ with the open set on which the bottom right matrix entry is nonzero.
Indeed, write the matrix uniquely as $h_t l$ with $l$ lower triangular, apply $h_{-t}$ to the translation and take its negative weights.
Write
\begin{equation}
g n_\xi=n_{T_g \xi}p(g,\xi),\qquad p(g,\xi)\in P .
\label{eq:word-chart}
\end{equation}
Thus $T_g$ is the action in the open chart of $G_V/P$, locally biholomorphic on its domain.
Its first coordinate is the M\"obius action on $t$.
If the diagonal of the triangular factor is $a(q)$, this coordinate has derivative $q^{-2}$, since $q$ is the bottom right entry of the matrix of $g n_\xi$.

Write $\pi_-$ for projection to the negative weights.
The power $\gamma^j=(a(\lambda)^j,jz_0)$ then acts by
\begin{equation}
T_{\gamma^j}(t,x)
 =\big(\lambda^{-2j}t,\ a(\lambda)^j(x+j\pi_-h_{-t}z_0)\big).
\label{eq:word-gamma}
\end{equation}
The points $T_g0$, for those $g\in\Gamma$ at which $T_g0$ is defined, are Zariski dense in $Z$, since \eqref{eq:word-chart} gives a surjective regular projection on the open set.
They also determine holomorphic germs at $0$.
Indeed, give $t$ weight 2 and the coordinates of $V[\ell]$, $\ell<0$, weight $-\ell$.
For a nonzero germ vanishing on the orbit near $0$, let $Q$ be its lowest weighted term, of weighted degree $\mu$.
For any orbit point $(t,x)$, near $0$ or not, the points in \eqref{eq:word-gamma} belong to the orbit and tend to $0$.
Substitute them into the germ and multiply by $\lambda^{j\mu}$.
The error tends to zero, since each higher weight contributes exponential decay against a polynomial in $j$.
More explicitly, the ordinary Taylor remainder after degree $\mu$ is $O((1+j)^{\mu+1}|\lambda|^{-j(\mu+1)})$ before multiplication.
Thus the polynomial $Q(t,x+j\pi_-h_{-t}z_0)$ tends to zero.
It vanishes identically in $j$, so setting $j=0$ gives $Q=0$ on the orbit, contradicting Zariski density.

\emph{A finite set of contractions.}
Let $U,U'$ be the open balls of radii $1,1/2$ about zero for a Euclidean norm on $Z$ with orthogonal coordinate axes.
We call $g\in\Gamma$ a possible letter if $T_g$ is defined near $\overline U$, maps $\overline U$ into $U'$ and has derivative norm at most $1/2$ on $\overline U$.
The possible letters include all large powers of $\gamma$ by \eqref{eq:word-gamma}.
Write $A^j$ for the words of length exactly $j$ in a set $A$.
We claim that for some finite nonempty set $A$ of possible letters, every plurisubharmonic function on $U$ equal to $-\infty$ on the compact set
\[
J=\bigcap_{j\ge1}\ \bigcup_{h\in A^j} T_h(\overline U)
\]
is identically $-\infty$.

Put $M_F w=\sup_F w$.
We first choose $A$ and $C_2>0$ so that each plurisubharmonic $w\le0$ on $U$ with $M_{U'}w\ge-1$ admits a $g\in A$ satisfying
\begin{equation}
M_{T_gU'}w\ge-C_2,\qquad M_{T_gU}w-M_{T_gU'}w\le1/2.
\label{eq:word-selection}
\end{equation}
Otherwise, enumerate the possible letters and choose $w_j$ failing this test for the first $j$ letters with $C_2=j$.
The regularized upper limit $w(\xi)=\limsup_{j\to\infty,y\to \xi}w_j(y)$ is plurisubharmonic by the upper envelope and decreasing limit theorems \cite[I, (5.4) and (5.7)]{Dem}.
It is at least $-1$ somewhere on $\overline{U'}$ by compactness.
For $p\in U$, write
\[
 \nu_p=\lim_{r\downarrow0}\frac{\sup_{\|\xi-p\|<r}w(\xi)}{\log r}.
\]
This is the Lelong number of $dd^c w$ by \cite[III, (6.9\,c), pp.~164--165]{Dem}.
Indeed, the supremum on the open ball lies between those on the spheres of radii $r/2$ and $r$ by the maximum principle.
Thus Siu's theorem \cite{Siu}, in the form \cite[III, (8.5)]{Dem}, makes each set $\{\nu_p\ge\epsilon\}$ with $\epsilon>0$ analytic.
It is proper since $\nu_p=0$ at every point with $w(p)>-\infty$.

Choose an integer $j_0\ge1$ with $T_{\gamma^{j_0}}\overline U\subset U'$.
Let $m_0$ be the largest coordinate weight used for the Taylor expansion and fix $b_0>m_0\log|\lambda|$.
The points of $U$ with Lelong number at least $1/(8j_0b_0)$ form a proper analytic subset $S_0$.
If $0\notin S_0$, take $h=\gamma$ and $p=T_h0=0$.
Otherwise, a nonzero holomorphic germ at $0$ vanishes on $S_0$, so by uniqueness of germs some orbit point $p=T_h0\in U'$ with $h\in\Gamma$ lies outside $S_0$.
In both cases, $\nu_p<1/(8j_0b_0)$.
For all large $j$, the element $g_j=h\gamma^j$ is a possible letter and $T_{g_j}U'$ contains the ball of radius $e^{-b_0 j}$ about $p$.
Indeed, \eqref{eq:word-gamma} contracts with its derivative on bounded sets.
Applying the local inverse of $T_h$, then undoing the diagonal factors and the polynomial shear in \eqref{eq:word-gamma}, sends that ball into a ball of radius tending to zero, since $\pi_-z_0=0$.
Indeed, for $\delta=b_0-m_0\log|\lambda|$, the diagonal inverse gives size $O(e^{-\delta j})$ and the inverse shear adds $O(j e^{-\delta j})$.

Set $\sigma_j=M_{T_{g_j}\overline U}w$.
Then $\liminf \sigma_j/j\ge-b_0\nu_p>-1/(8j_0)$.
As $T_{g_{j+j_0}}\overline U\subset T_{g_j}U'$, for some large $j$ we have $\sigma_j-M_{T_{g_j}U'}w<1/4$.
Otherwise, summing in steps of $j_0$ contradicts the lower bound.
For this fixed $j$, compactness bounds $\limsup_{i\to\infty} M_{T_{g_j}\overline U}w_i$ above by $\sigma_j$.
Openness bounds $\limsup_{i\to\infty} M_{T_{g_j}U'}w_i$ below by $M_{T_{g_j}U'}w>-\infty$.
A subsequence thus satisfies both tests, a contradiction.

For any plurisubharmonic function not identically $-\infty$ on $U$, pull it back by one letter of $A$ to get a bounded-above plurisubharmonic function $w$ not identically $-\infty$.
Put $\theta=M_Uw-M_{U'}w$.
If $\theta>0$ apply \eqref{eq:word-selection} to $(w-M_Uw)/\theta$.
Pulling back by the selected letter loses at most $C_2\theta$ in the supremum and reduces the difference to at most $\theta/2$.
If $\theta=0$ the maximum is attained inside $U$ and any letter works.
Repeating gives nested compact images of diameter tending to zero with summable losses.
The original function is finite at the common point by upper semicontinuity.
This proves the claim about $J$.

\emph{Approximating the diagonal.}
Since $A$ is finite, the nested compact sets defining $J$ give $J=\bigcup_{g\in A}T_gJ$.
Starting at $\xi_0=\xi\in J$, choose successively $g_i\in A$ and $\xi_i\in J$ with $\xi_{i-1}=T_{g_i}\xi_i$.
For each $i\ge1$, take $q_i\in\C^*$ and $l_i$ in the group of lower unipotents extended by $V_{\ge0}$ such that
\[
g_i n_{\xi_i}=n_{\xi_{i-1}}a(q_i) l_i.
\]
Compactness bounds $l_i$ and $|q_i|$ uniformly.
The first coordinate of $T_{g_i}$ has derivative $q_i^{-2}$, so $\sqrt2\le |q_i|\le C_3$ for a fixed $C_3$.
For $Q_j=q_1\cdots q_j$,
\[
g_1\cdots g_j n_{\xi_j}=n_\xi a(Q_j)L_j .
\]
The $j$ factors of $L_j$ are the conjugates
\[
 a(q_{i+1}\cdots q_j)^{-1}l_i a(q_{i+1}\cdots q_j).
\]
Each conjugate stays bounded by nonnegativity of the weights, including weight 2 on the lower unipotents.
The entries of $L_j$ and $L_j^{-1}$ are bounded by a polynomial in $1+j$.
Lower unipotent parameters add, and each of the $j$ translations is acted on by a lower unipotent of parameter $O(j)$, polynomially in that parameter.

For $1\le|r|\le 2^{k/2}$, stop at the first $j$ with $|Q_j|\ge|r|$, with $Q_0=1$ and $L_0$ the identity.
Then $0\le j\le k$ and $1/C_3\le |r/Q_j|\le1$, so
\[
(g_1\cdots g_j)^{-1}n_\xi a(r)=n_{\xi_j}L_j^{-1}a(r/Q_j).
\]
Consequently for any fixed compact neighborhood $P_0$ of the identity in $P$ and some integer $d$ we have, for all large $k$,
\begin{equation}
n_\xi p\,a(r)\in A^{\le k} B(k^d)
\quad(\xi\in J,\ p\in P_0,\ 1\le|r|\le 2^{k/2}).
\label{eq:word-return}
\end{equation}
Indeed, $a(r)^{-1}p\,a(r)$ remains bounded, and multiplication in $G_V$ is polynomial.

For fixed $\xi,p$, the annulus in \eqref{eq:word-return} projects to $\xi$ in the chart (\cref{fig:annulus}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
  \draw[fill=black!12] (0,0) circle (1.45);
  \draw[fill=white] (0,0) circle (.52);
  \node at (0,0) {$0$};
  \draw (-1.04,1.01) -- (-1.60,1.01) node[left] {$|r|=2^{k/2}$};
  \draw (-.37,-.37) -- (-1.16,-1.16) -- (-1.60,-1.16) node[left] {$|r|=1$};
  \coordinate (r) at (.98,0);
  \fill (r) circle (1.5pt) node[above] {$r$};
  \begin{scope}[shift={(6.9,0)}]
    \draw (0,0) circle (1.45);
    \draw[dashed] (0,0) circle (.725);
    \node at (0,1.15) {$U$};
    \draw[fill=black!12] (-.04,-.08) ellipse (.54 and .45);
    \draw[fill=black!30] (-.11,0) ellipse (.22 and .17);
    \coordinate (xi) at (-.12,0);
    \draw (xi) -- (-.73,.55) node[above left,inner sep=1pt] {$\xi$};
    \draw (.513,.513) -- (1.05,1.05) -- (1.64,1.05) node[right] {$U'$};
    \draw (.50,-.08) -- (1.64,-.08) node[right] {$T_{g_1}\overline U$};
    \draw (.02,-.14) -- (.91,-1.03) -- (1.64,-1.03) node[right] {$T_{g_1g_2}\overline U$};
  \end{scope}
  \draw[->,semithick,shorten >=2pt] (r) -- (xi)
    node[midway,above=3pt] {$n_\xi p\,a(r)\longmapsto n_\xi P$}
    node[midway,below=3pt] {$G_V\longrightarrow G_V/P$};
  \fill (xi) circle (1.5pt);
\end{tikzpicture}
\caption{The annulus over $\xi\in J$ (schematic).
The first $j$ letters give both $\xi\in T_{g_1\cdots g_j}\overline U$ and $|Q_j|\ge2^{j/2}$.}
\label{fig:annulus}
\end{figure}

\emph{Propagation along the diagonal.}
We extend \eqref{eq:word-return} to an estimate for all starting points of polynomial size.
There is an $\eta>0$ such that for each integer $b\ge1$ some integer $d(b)$ gives, for all large $k$ and all plurisubharmonic $v$ on $G_V$,
\begin{equation}
\sup_{g\in B(k^b),\ 1\le|r|\le e^{\eta k}}v(g a(r))
\ \le\ \sup_{A^{\le k} B(k^{d(b)})}v .
\label{eq:word-propagation}
\end{equation}
First take $g\in B(2)$.
Choose a connected relatively compact open set $\Omega$ in $G_V$ containing $B(2)$ and all $n_\xi p$ with $\xi\in U$, $p\in P_0$.
A plurisubharmonic function on $\Omega$ equal to $-\infty$ on $J_0=\{n_\xi p\mid \xi\in J,\ p\in P_0\}$ is identically $-\infty$.
Indeed, restriction to $\xi$ for each $p$ in the interior of $P_0$ gives poles on an open set by the property of $J$.

With $d$ from \eqref{eq:word-return}, take $M_0>\sup_{A^{\le k} B(k^d)}v$.
On $\Omega$, set
\[
u(g)=-\log\sup\lbrace R\ge1\mid v(g a(r))< M_0\ \text{for all }1\le|r|\le R\rbrace .
\]
For large $k$, the bound at $|r|=1$ holds by compactness of $\overline\Omega$ and the empty word.
Compactness of closed annuli gives upper semicontinuity of $u\le0$.
On a closed holomorphic disc $g(\zeta)$ in $\Omega$, choose a polynomial $Q$ with $\mathrm{Re}\,Q>u\circ g$ on the unit circle.
For $0<|\alpha|\le1$, put $r(\zeta)=\alpha e^{-Q(\zeta)}$.
Where $|r|>1$, the maximum principle gives $v(g(\zeta)a(r(\zeta)))<M_0$.
Indeed, the strict bound holds on the boundary since $|r|<\exp(-u\circ g)$ on the unit circle and $|r|=1$ elsewhere on the boundary.
Where $\mathrm{Re}\,Q<0$, varying $\alpha$ tests the whole annulus $1\le|r|\le\exp(-\mathrm{Re}\,Q)$, giving $u\circ g\le\mathrm{Re}\,Q$.
Elsewhere, this follows from $u\le0$.
For the submean inequality, approximate continuous strict boundary majorants from above by real trigonometric polynomials, then decrease the majorants to $u\circ g$.
Thus $u$ is plurisubharmonic.

There is a uniform $\epsilon>0$ such that every nonpositive plurisubharmonic function on $\Omega$ bounded above by $-1$ on $J_0$ is at most $-\epsilon$ on $B(2)$.
Otherwise, choose nonpositive plurisubharmonic functions $w_j$ with $w_j\le-1$ on $J_0$ and $w_j(g_j)>-2^{-j}$ at some $g_j\in B(2)$.
Pass to a subsequence on which $g_j$ converges.
In a fixed coordinate neighborhood about the limit, the ball submean inequality bounds the integrals of $-w_j$ on a common smaller ball by $C_4 2^{-j}$ for all late $j$.
The sum of the $w_j$ over this tail is plurisubharmonic by decreasing limits \cite[I, (5.4)]{Dem}, finite almost everywhere on that ball and $-\infty$ on $J_0$, a contradiction.
Apply this to $2u/(k\log2)$ using \eqref{eq:word-return}.
We obtain the desired comparison for $g\in B(2)$ and $1\le |r|\le e^{2\eta k}$ with $4\eta<\epsilon\log 2$, by letting $M_0$ decrease.

Now, put $R=k^b$ and write $g=(s_1 a(t)s_2,z)\in B(R)$ with $s_1,s_2\in\SUtwo$ and $1\le t\le R$ by singular value decomposition.
For $1\le |r|\le e^{\eta k}$, absorb its phase into $s_2$ so that $r$ is positive.
Consider the holomorphic map on the closed strip $0\le\mathrm{Re}\,\zeta\le1$,
\[
\zeta\longmapsto (s_1 a(t^{2\zeta})s_2,\ R^{2\zeta-1}z)\,a(r^{2(1-\zeta)}).
\]
At $1/2$, this is $g a(r)$ with the original phase included.
On the first edge, the first factor lies in $B(2)$, and the diagonal parameter has modulus $r^2\le e^{2\eta k}$.
On the other edge, the whole image lies in $B(R^2)$.
The strip image is relatively compact for fixed $k$, so the bounded-above subharmonic maximum principle gives \eqref{eq:word-propagation} with $d(b)=\max(d,2b)$.

\emph{From the diagonal to group balls.}
We can choose a compact set $F\subset G_V$ and a fixed positive integer $m$ such that
\[
B(R)\subset\big(F\lbrace a(r)\mid 1\le r\le R\rbrace\big)^m F,\qquad R\ge1 .
\]
Indeed, the translates by $\SLtwo$ of positive weight vectors span $V$, since every nontrivial irreducible has a positive weight.
Choose a basis of such translates.
A translation by $\beta s y$, with $y$ of weight $j>0$, $s$ fixed and $|\beta|=O(R)$, is
\[
s a(R)\,(1,\beta R^{-j}y)\,a(R)^{-1} s^{-1}.
\]
The middle factor stays bounded and a fixed Weyl element conjugates $a(R)$ to its inverse.
Translations add, and one further diagonal factor suffices for $\SLtwo$ by singular value decomposition.

With $R=e^{\eta k}$, apply \eqref{eq:word-propagation} from left to right to $x\mapsto v(hxy)$ for the accumulated word $h$ and any remaining product $y$.
Start with $b=1$.
At each step, polynomial multiplication gives a new integer exponent $b'$ with $B(k^{d(b)})F\subset B(k^{b'})$.
The $m$ steps use at most $mk$ letters and have thresholds independent of $v$.
Thus, for some fixed $b_1$,
\[
\sup_{B(e^{\eta k})} v\le\sup_{A^{\le mk} B(k^{b_1})}v .
\]
We absorb the polynomial radius by repeating the estimate at half the previous length.
Choose $k_0$ so the estimate holds and $k^{b_1}\le e^{\eta\lfloor k/2\rfloor}$ for $k\ge k_0$.
Induct on $k$ simultaneously for all plurisubharmonic functions to replace $B(k^{b_1})$ by $B(e^{\eta k_0})$ at word cost at most $2mk$ in total.
Below $k_0$, use the empty word.
For $k\ge k_0$, apply the induction hypothesis at $\lfloor k/2\rfloor$ to the left translates, using $mk+2m\lfloor k/2\rfloor\le2mk$.
Replacing $k$ by $\lfloor k/(2m)\rfloor$ gives \eqref{eq:words} with $0<c<\eta/(2m)$ and $C=e^{\eta k_0}$ in our coordinates.
Applying it to absolute values of polynomials gives the polynomial hull conclusion.
\end{proof}
\section{Invariant functions and finite-dimensional spaces}\label{sec:actions}
Bounds on the group give invariance and regularity along the orbits of any holomorphic action.
For relatively compact projection, we use the ordinary closure.

\begin{lemma}[Relatively compact projection]\label{lem:compact}
Let $V^{\SLtwo}=0$ and let $\Delta\subset G_V$ be a subgroup whose projection is Zariski dense in $\SLtwo$ and has compact ordinary closure $K$.
After conjugation in $G_V$, the ordinary closure of $\Delta$ is $\SUtwo\ltimes R_0$ for a real $\SUtwo$-invariant subspace $R_0\subset V$.
Its Zariski closure is then $\SLtwo\ltimes(R_0+iR_0)$.
\end{lemma}

\begin{proof}
We adapt the argument for the adjoint representation in \cite[Lemma~7.6]{Adachi}.
We use the closed subgroup theorem \cite[Theorem~6.15]{CL} for ordinary closures.
Averaging a Hermitian inner product puts $K$ in $\SUtwo$.
Since $K$ is infinite and compact, its Lie algebra is nonzero.
The complex span of this algebra is invariant under $K$, hence under $\SLtwo$ by Zariski density.
It is therefore all of $\mathfrak{sl}_2(\C)$ by simplicity, so $K=\SUtwo$ by dimension and connectedness.

The closed additive subgroup $R_0=\overline\Delta\cap V$ is invariant under $K$ by continuity.
Modulo its identity component, it is discrete, so $K$ fixes every point of this quotient.
The identity component is a real vector subspace.
The quotient of $V$ by that subspace has no nonzero fixed vector, since averaging would lift one to a $K$-fixed and hence $\SLtwo$-fixed vector.
Thus $R_0$ equals its identity component.

The image $J$ of $\overline\Delta$ in $K\ltimes(V/R_0)$ is closed since $\overline\Delta$ contains the kernel.
It projects injectively to a dense subgroup of $K$.
By \cite[Lemma~7.3]{Adachi} applied to the projection $K\ltimes(V/R_0)\to\SLtwo$, $J$ is not discrete.
Indeed, positive dilations of $V/R_0$ act by automorphisms preserving the projection.
For (a), take a product neighborhood inside the prescribed identity neighborhood.
For any two elements projecting into its first factor, a common sufficiently small dilation brings both into the product by shrinking their translations.
For (b), the projection of $J$ is dense in the compact group $K$, so it is relatively compact and, like $K$, Zariski dense in $\SLtwo$.

The projected Lie algebra of $J$ is now nonzero and invariant under $K$ by density, hence all of $\mathfrak{su}(2)$.
The projection is an isomorphism onto $K$ by the inverse function theorem and connectedness.
The compact group $J$ fixes a point of $V/R_0$ by averaging.
Moving this point to zero gives $\overline\Delta=K\ltimes R_0$.
Taking complex Zariski closures gives the assertion, since a polynomial vanishing on $R_0$ vanishes on its complex span.
\end{proof}

\begin{theorem}[Stability under the full group]\label{thm:stability}
Let $V^{\SLtwo}=0$, let $\Delta$ be a Zariski dense subgroup of $G_V$, and let $G_V$ act holomorphically on a complex manifold $X$.
\begin{enumerate}
\item\label{it:psh-stable}
If the projection of $\Delta$ to $\SLtwo$ is unbounded, every $\Delta$-invariant plurisubharmonic function on $X$ is $G_V$-invariant.
\item\label{it:finite-stable}
Every finite-dimensional $\Delta$-stable space of holomorphic functions on $X$ is $G_V$-stable with algebraic action.
For left translations on $G_V$, its functions are regular.
For the affine action on $V$, every equivariant holomorphic map into an $m$-dimensional complex representation of $\Delta$, $m\ge1$, is polynomial of degree at most $m-1$.
\end{enumerate}
\end{theorem}

For the adjoint representation, the last bound is \cite[Theorem~7.1(a)]{Adachi}.
Almira and Hu \cite[Theorem~2.1 and Remark~2.2]{AH} prove the same bound for function spaces on $\R^n$ stable under all translations and certain linear groups, whereas (b) needs stability only under a Zariski dense subgroup of $G_V$.
In (a), some condition on the projection is needed by the example of $\SUtwo$ in \cref{subsec:earlier}.
The same example contradicts the statement of \cite[Proposition~10.7.1]{Win}, which does not contain the discreteness that \cite[Remark~3.7.4]{Win} specifies.

\begin{proof}
We prove (a) and the growth estimate needed in (b) by pulling back to $G_V$.
When the projection is relatively compact, \cref{lem:compact} will give holomorphic uniqueness in place of the growth estimate.

\textup{(a)} Fix $A,c,C$ as in \cref{thm:words} and a sufficiently large integer $k_0$.
If a plurisubharmonic function $u$ on $G_V$ satisfies $u(ag)\le u(g)+C_a$ for all $a\in A$ and $g\in G_V$, take $k=k_0+\lceil c^{-1}\log R\rceil$ for $R\ge1$.
Then \eqref{eq:words} gives
\[
 \sup_{B(R)}u\le\sup_{B(C)}u+k\max\{0,\max_{a\in A}C_a\}.
\]
For $C_a=0$, this bounds $u$ from above on $G_V$.
The function is constant on each translate of a complex one-parameter subgroup by the subharmonic Liouville theorem.
These subgroups generate the connected group $G_V$.
Let $v$ be a plurisubharmonic function on $X$ satisfying $v(ax)\le v(x)$ for all $a\in A$ and $x\in X$.
For each $x\in X$, apply this argument to $u(g)=v(gx)$.
Thus $v$ is constant on every $G_V$-orbit, proving (a).

\textup{(b)} Let $f$ be a column whose entries form a basis of a nonzero finite-dimensional $\Delta$-stable space.
First suppose the projection is unbounded.
For fixed $x\in X$, the plurisubharmonic function $u(g)=\log^+\|f(gx)\|$ satisfies $u(ag)\le u(g)+C_a$ with $C_a$ the positive part of the logarithm of the substitution matrix norm.
Thus $f(gx)$ has polynomial growth on $G_V$.
On the chart where the top left matrix entry $\alpha$ is nonzero, the other entries are $\beta,\eta,(1+\beta\eta)/\alpha$.
The growth is polynomial in $|\alpha|,|\alpha|^{-1},|\beta|,|\eta|$ and the translation norm.
Cauchy estimates give Laurent polynomials in $\alpha$ with polynomial coefficients in the other variables.
Interchanging the columns with a sign gives the other chart, so the orbit functions are regular.

Since the entries of $f$ are linearly independent, the columns $f(x)$ for $x\in X$ span the target.
In both cases, choose points $x_i$ whose columns $f(x_i)$ form a basis.
Define $\tau(g)$ by $\tau(g)f(x_i)=f(gx_i)$.
For $g\in\Delta$, we have
\[
 f(gx)=\tau(g)f(x)\qquad(x\in X).
\]
For unbounded projection, this extends to $G_V$ by regularity and Zariski density.
Otherwise, it extends first by continuity to $\overline\Delta$.
By \cref{lem:compact} and Zariski density, its Lie algebra spans the complex Lie algebra of $G_V$.
Thus the identity extends holomorphically to $G_V$, by taking products of complex one-parameter subgroups in spanning directions.
Applying it twice gives $\tau(gh)=\tau(g)\tau(h)$ on a basis, so $\tau$ is a holomorphic representation.

The entries of $\tau$ are already regular in the unbounded case.
For the other case, first restrict $\tau$ to $\SLtwo$.
On the diagonal torus, it is algebraic, since it splits into integral characters on the unit circle and the formula extends by holomorphicity.
The upper and lower unipotent generators shift weights by two in opposite directions.
Their infinitesimal matrices are nilpotent, so the two unipotent subgroups act polynomially.
Triangular factorization on the open chart of \eqref{eq:word-chart} and its translates proves algebraicity on $\SLtwo$.
The commuting infinitesimal matrices for $V$ have finitely many joint weights.
The connected group $\SLtwo$ permutes these linear forms by conjugation, hence fixes each one.
They vanish since $V$ has no trivial summand.
Simultaneous triangularization therefore makes the matrices strictly upper triangular, so the exponential on $V$ terminates.
This proves algebraicity in both cases, also for the dual action on functions by inverse substitution.

On $G_V$, evaluation at the identity gives regularity.
On $V$, the components of an equivariant map span a stable space of dimension at most $m$, and evaluation on translations of zero gives polynomiality.
The space is closed under directional differentiation by polynomial interpolation in the translation parameter.
For a component of degree $d$, choose a direction on which its top form is nonzero.
The component and its first $d$ derivatives in that direction have distinct degrees, so $d+1\le m$.
\end{proof}

\begin{proof}[Proof of \cref{thm:winkelmann}]
Let $T=V^{\SLtwo}$.
The abelianization of $G_V$ is the vector group $T$, since $\SLtwo$ is perfect and the vectors $sz-z$ span the nontrivial summands.
It is reductive exactly when $T=0$.
If $T=0$, \cref{thm:stability} makes every invariant holomorphic function regular, hence constant by density.
If $T\ne0$, the inverse image of $\Z$ under a surjective algebraic homomorphism $G_V\to\C$ is Zariski dense and has nonconstant invariant exponentials, by Winkelmann's general argument \cite[p.~193]{Win}.
\end{proof}
\section{Translation classes and periods}\label{sec:classes}
We now allow trivial summands in $V$ and relatively compact projections.
A subgroup of $\SLtwo$ is Zariski dense if and only if it has no finite orbit on the projective line, by \cite[Lemmas~6.6 and 6.7]{Adachi} applied to its lift with zero translations in the adjoint semidirect product $G_{V_2}$.

\begin{definition}[Periods and translation classes]\label{def:classes}
Let $\Gamma\subset G_V$ be a subgroup with Zariski dense projection $\rho(\Gamma)$.
\begin{enumerate}
\item Let $T=V^{\SLtwo}$. The \emph{periods} form the subgroup $L\subset T$
obtained by projecting $b(\Gamma)$ along the nontrivial isotypic components.
\item For $p\ge1$, define
\[
 \delta_p\colon\Hom_{\SLtwo}(V,V_p)\longrightarrow
 H^1(\Gamma,V_p),\qquad P\longmapsto[P b].
\]
Here, $[P b]$ is the \emph{translation class} of $P b$, and $\Gamma$ acts through $\rho$.
A coboundary has the form
$g\mapsto q-\rho(g)q$. Set
$r_p=\dim\ker\delta_p$ and $Y=\bigoplus_{p\ge1}V_p^{\,r_p}$.
We regard $Y$ as the quotient of $V$ by the intersection of the kernels of all $P\in\ker\delta_p$, $p\ge1$.
\end{enumerate}
\end{definition}

We show that $Y$ is the largest quotient of $V$ without a trivial summand on which $\Gamma$ has a fixed point, and that a change of origin makes the action on $Y$ linear.

\begin{theorem}[Invariant functions]\label{thm:functions}
Let $\Gamma\subset G_V$ be as in \cref{def:classes}.
After an equivariant linear change of coordinates and a shift of origin, one can write
\[
 V=T\oplus V'\oplus Y,\qquad z=(t,x,y),
\]
where $V'$ has no trivial summand, the projected lift $\Gamma'\subset G_{V'}$ is Zariski dense and the cocycle has zero component in $Y$.
Every quotient representation of $V$ without a trivial summand on which the affine action fixes a point factors through the projection to $Y$.
\begin{enumerate}
\item On $V$, the $\Gamma$-invariant entire functions are precisely $F(t,y)$ with $F$ entire, $L$-periodic in $t$ and $\SLtwo$-invariant in $y$.
On $G_V$, the left $\Gamma$-invariant holomorphic functions are precisely $F(t,s^{-1}y)$ at $(s,z)$ with $F$ entire and $L$-periodic in $t$.
\item If $\rho(\Gamma)$ is unbounded, the same formulas hold for the invariant plurisubharmonic functions, with $F$ plurisubharmonic.
\item If $\Gamma$ is discrete, $\Gamma\backslash G_V$ is not holomorphically separable and hence is not Stein.
If also $T=0$, the quotient is biholomorphic to $(\Gamma'\backslash G_{V'})\times Y$ and all holomorphic functions on it are pulled back from $Y$.
\end{enumerate}
\end{theorem}

\begin{proof}
We construct the coordinates so that commutators act on the $G_{V'}$ factor alone and their image there is Zariski dense.

\emph{The change of origin.}
By complete reducibility and Schur's lemma, $\Hom_{\SLtwo}(V,V_p)$ is the dual of the multiplicity space of $V_p$.
Choose a basis ending in a basis of $\ker\delta_p$ for each $p\ge1$.
The last $r_p$ projected cocycles are coboundaries.
Subtracting their centers makes these components zero, leaving injective class maps on $V'$.
Each irreducible projection of a quotient as in the statement belongs to the corresponding $\ker\delta_p$, hence factors through $Y$.
Complete reducibility gives the asserted factorization.
For a change of origin by $q$, the translation coordinate of a point in $V$ or $G_V$ becomes $z-q$.
An acting element $(s,z)$ becomes $(s,z-q+sq)$ by conjugation.

\emph{Density.}
The Zariski closure of $\Gamma'$ is an algebraic subgroup and projects onto $\SLtwo$ since images of algebraic group homomorphisms are closed \cite[Lemma~1.40, Theorem~1.45, Theorem~5.39 and Remark~5.42]{Mil}.
The kernel is an $\SLtwo$-invariant subspace of $V'$ by conjugation and Zariski density of the integer multiples of a nonzero translation in its complex line.
If the kernel is proper, some equivariant surjection $V'\to V_p$ kills it.
The resulting algebraic image of the closure in $\SLtwo\ltimes V_p$ projects bijectively onto $\SLtwo$, hence isomorphically as a Lie group \cite[Appendix~G.2, p.~184]{CL}.
The inverse image of $\SUtwo$ is compact and fixes a point by averaging.
Its Zariski closure still projects onto $\SLtwo$, so the whole image fixes this point.
This contradicts injectivity of the class map on $V'$.

The group $\SLtwo$ is perfect since its elementary unipotents are commutators with diagonal matrices and generate it.
The differences $sx-x$ span $V'$ because it has no trivial quotient, and all their scalar multiples are again such differences.
Thus $G_{V'}$ is perfect.
Since the commutator map is regular and pairs from $\Gamma'$ are Zariski dense, the commutator subgroup of $\Gamma'$ is also Zariski dense.
If $\rho(\Gamma)$ is unbounded, its commutator subgroup is unbounded as well.
Otherwise, the latter would have closure conjugate to $\SUtwo$ by \cref{lem:compact} with $V=0$, and $\rho(\Gamma)$ would normalize that closure.
The normalizer of $\SUtwo$ in $\SLtwo$ equals $\SUtwo$ by uniqueness up to scale of its invariant Hermitian metric and the determinant condition.

\textup{(a), (b)} Use the biholomorphism
\[
 (s,z)\longmapsto ((s,x),t,s^{-1}y)\in G_{V'}\times T\times Y.
\]
The first factor transforms by $\Gamma'$, the second by periods and the third is fixed.
Commutators therefore act on the first factor alone.
On each slice with $t$ and $s^{-1}y$ fixed, the span of an invariant holomorphic function is stable under the projected commutators.
By \cref{thm:stability}, the restriction of the function to the slice is regular and hence constant by density.
If $\rho(\Gamma)$ is unbounded, \cref{thm:stability} gives constancy of invariant plurisubharmonic functions on the slice.
Evaluation at the identity gives the group formulas.
Pullback by $(s,z)\mapsto z$ gives the formulas on $V$, since independence of $s$ is exactly $\SLtwo$-invariance in $y$.
Substitution proves the converses.

\textup{(c)} A discrete subgroup acts freely and properly by left translation.
Each slice above contains points in distinct orbits since the slice has positive dimension and orbits are discrete.
No holomorphic function on the quotient separates these points.
When $T=0$, the transformed lift lies in the closed subgroup $G_{V'}$ and is discrete there, giving the asserted product.
\end{proof}

For example, a cocycle graph over $\mathrm{SL}(2,\Z)$ is discrete.
No projective orbit is finite since upper and lower nonidentity unipotents have distinct unique periodic lines, as in \cite[Section~7.5]{Adachi}.
For discrete $\Gamma\subset G_{V_2}$ with Zariski dense projection, \cite[Proposition~7.11]{Adachi} shows that $\Gamma\backslash G_{V_2}$ is not Stein.

\begin{theorem}[Constancy on the affine space]\label{thm:criterion}
Let $\Gamma\subset G_V$ be as in \cref{def:classes}. Write $K$ for the ordinary closure of $\rho(\Gamma)$.
\begin{enumerate}
\item\label{it:entire}
Every $\Gamma$-invariant entire function is constant if and only if
$(Y=0\text{ or }Y\simeq V_1)$ and no nonzero complex-linear form on $T$
takes integer values on $L$.
\item\label{it:unbounded}
If $K$ is unbounded, every $\Gamma$-invariant plurisubharmonic function is constant
if and only if $(Y=0\text{ or }Y\simeq V_1)$ and $L$ spans $T$ over $\R$.
\item\label{it:compact}
Suppose $K$ is compact and write $V_{\R}$ for the underlying real space of $V$.
Every $\Gamma$-invariant plurisubharmonic function is constant
if and only if the action preserves no nonempty proper real affine subspace of $V$.
Equivalently, for every finite-dimensional irreducible continuous real representation $M$ of $K$, the map
\[
 \Hom_K(V_{\R},M)\longrightarrow H^1(\Gamma,M),
 \qquad P\longmapsto [P b],
\]
is injective.
\end{enumerate}
\end{theorem}

Valli\`eres \cite[Theorem~2]{Val} gives the holomorphic test for discrete periods of full complex rank, with a proof from Capocasa and Catanese \cite{CC}.
It can differ from the plurisubharmonic test for a single trivial summand (\cref{ex:periods}).
The test in (c) expresses affine irreducibility, as in the criterion of Bekka, Pillon and Valette \cite[Proposition~2.3]{BPV} for non-coboundaries.

\begin{proof}[Proof of \cref{thm:criterion}]
For (a) and (b), we use \cref{thm:functions}.
For (c), we determine the ordinary closure of $\Gamma$.

\textup{(a), (b)} On $V_1$, the nonzero vectors form one $\SLtwo$-orbit.
A plurisubharmonic function constant there has the same value at zero by upper semicontinuity and the submean inequality.
Any other nonzero $Y$ admits a nonconstant invariant polynomial, the determinant on two standard copies or the discriminant on $V_p$ for $p\ge2$.
Indeed, on a product of $p$ linear forms the discriminant is the product of the squared pairwise determinants of their coefficients.
In either case, the squared modulus of the invariant polynomial is plurisubharmonic.

On $T$, a nonzero complex-linear form $\ell$ integral on $L$ gives the nonconstant periodic function $e^{2\pi i\ell}$.
If no such form exists, $L$ spans $T$ over $\C$.
In coordinates for a basis from $L$, periodic entire functions descend by $t_j\mapsto e^{2\pi i t_j}$ to a product of punctured planes.
By uniqueness of Laurent coefficients, an index $\alpha$ with nonzero coefficient satisfies $e^{2\pi i\alpha\cdot l}=1$ for every $l\in L$.
Thus only the constant term remains.

If $L$ spans $T$ over $\R$, a real basis from $L$ gives a compact parallelepiped on which every periodic plurisubharmonic function has a global upper bound.
Liouville's theorem gives constancy.
Otherwise, a nonzero real-linear form vanishing on $L$ is an invariant pluriharmonic function.
The two tests now follow from \cref{thm:functions}.

\textup{(c)} Suppose $K$ is compact.
Identify $V/T$ with $V'\oplus Y$.
Apply \cref{lem:compact} to the projected lift on $V/T$.
After a shift of origin chosen for this real action, the projected closure is $K\ltimes R_0$, with $R_0$ a real $K$-invariant subspace.
The group $K$ is conjugate to $\SUtwo$ and is perfect.
Indeed, each element of $\SUtwo$ is conjugate in $\SUtwo$ to the square of a diagonal element.
That square is the commutator of the diagonal element with a signed interchange of the axes.
The differences $sx-x$ for $s\in K$, $x\in R_0$ span $R_0$ over $\R$ by averaging, since $V/T$ has no $K$-fixed vectors other than zero.
Thus $K\ltimes R_0$ is perfect.

Products of commutators of the lift therefore project densely onto $K\ltimes R_0$ by continuity.
Their periods vanish, so the closure contains this whole factor with zero period.
Cancelling it in each lift gives
\begin{equation}\label{eq:compact-closure}
 \overline\Gamma=(K\ltimes R_0)\times\overline L
 \quad\text{in } G_{V/T}\times T .
\end{equation}
In particular, $\Gamma$ cannot be discrete.
Upper semicontinuity applied to limits of elements and their inverses gives invariance under the closure.
Thus on either $V$ or $G_V$ the invariant plurisubharmonic functions are exactly those invariant separately under $K$, translations by $R_0$ and translations by $L$.

One can recover $R_0$ as the intersection of the kernels of the real $K$-maps $P\colon V/T\to M$ to irreducibles for which the projected cocycle is a coboundary.
Indeed, the projected action then fixes a point, as does its closure, forcing $P R_0=0$.
Conversely, a map killing $R_0$ gives zero cocycle after the shift.
The irreducible projections of $(V/T)/R_0$ separate points by complete reducibility over $\R$.

Squared distance to a proper nonempty invariant real affine subspace, computed in a $K$-invariant Euclidean metric, is invariant and nonconstant.
It is plurisubharmonic by convexity.
In the absence of such a subspace, $R_0=V/T$ and $\mathrm{span}_{\R}L=T$, since $R_0\oplus\mathrm{span}_{\R}L$ is invariant in \eqref{eq:compact-closure}.
Translations by $R_0$ give independence of the $V/T$ coordinate.
Since the periods span $T$ over $\R$, the parallelepiped argument gives constancy in $t$.

Finally, the direction of a nonempty proper invariant real affine subspace is $K$-invariant.
Projecting the quotient by that direction onto a real irreducible gives a nonzero intertwiner taking $b$ to a coboundary.
Conversely, the inverse image of the corresponding fixed point under any such intertwiner is a proper nonempty invariant real affine subspace.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Here, $T=0$ and $L=0$.
By \cref{thm:functions}, the representation $Y$ of \cref{def:classes} is the largest quotient in the statement.
Its coordinate after the change of origin is $y=\pi(x)-q$ with $q$ fixed by $\Gamma$.
A second fixed point would differ from $q$ by a vector fixed by $\rho(\Gamma)$, hence by $\SLtwo$, so $q$ is unique.
The formulas in \cref{thm:functions} give (a) and (b), and \cref{thm:criterion} gives the last assertion.
\end{proof}

In these coordinates, the Zariski closure of $\Gamma$ is $\SLtwo\ltimes V'$, which preserves every function $F(y)$ with $F$ invariant under $\SLtwo$.

\begin{example}\label{ex:periods}
Let $V=T=\C$ have the trivial linear action and let $\Gamma=\SLtwo\times(\Z+\sqrt2\Z)$ in $G_V=\SLtwo\times\C$.
Here, $Y=0$ and $L=\Z+\sqrt2\Z$.
No nonzero complex-linear form takes integer values on $L$, so every invariant entire function is constant.
The invariant pluriharmonic function $\operatorname{Im}t$ is nonconstant.
\end{example}
\section{The least target dimension}\label{sec:degree}
For a representation $\sigma\colon\Gamma\to\mathrm{GL}(m,\C)$, a map $f\colon V\to\C^m$ is \emph{equivariant} if $f(\gamma\cdot z)=\sigma(\gamma)f(z)$ for all $\gamma\in\Gamma$ and $z\in V$.

\begin{theorem}[Least target dimension]\label{thm:degree}
Suppose $V^{\SLtwo}=0$ and $\Gamma$ is a Zariski dense subgroup of $G_V$.
Every nonzero equivariant holomorphic map from $V$ to an $m$-dimensional
complex representation of $\Gamma$ is polynomial. Its total degree $d$ satisfies
\begin{equation}\label{eq:degree}
 m\ge\binom{d+2}{2}-\epsilon(d),\qquad
 \epsilon(d)=\begin{cases}
 1 & \text{if }d=2\text{ or }4,\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
For each $d\ge0$, equality occurs for some $V$ and some representation,
even with $\Gamma=G_V$.
\end{theorem}

Under the hypotheses of \cref{thm:degree}, the span of the components is stable under $G_V$ by \cref{thm:stability}.
For unbounded projection, \eqref{eq:words} gives polynomial growth along orbits.
For relatively compact projection, the Lie algebra of $\overline\Gamma$ spans that of $G_V$ over $\C$, giving holomorphic uniqueness.
In either case, translation stability gives all derivatives.
For $V=V_p$, restricting a degree-$j$ leading form to the pure powers $w^p$, $w\in\C^2$, gives a binary form of degree $pj$.
If nonzero, its translates span all $pj+1$ dimensions.
Divisors of a leading monomial give a lower bound even when the restriction vanishes.
Mixed derivatives combine the counts on different summands, including repeated copies.
The two exceptional minima, $5$ and $14$, are attained by the derivative spaces of the determinant on symmetric two-by-two matrices and its square.

An equivariant map of degree $d$ gives a space of polynomials containing a member of degree $d$ together with all its derivatives and their $\SLtwo$-translates.

\begin{proposition}\label{prop:dimension}
Suppose $V^{\SLtwo}=0$.
Let $\mathcal F$ be a nonzero finite-dimensional space of polynomials on $V$ stable under $G_V$, and let $d$ be its largest degree.
Then $\dim\mathcal F\ge\binom{d+2}{2}-\epsilon(d)$, with $\epsilon(d)$ as in \eqref{eq:degree}.
For every $d\ge0$, equality occurs for some $V$ and $\mathcal F$.
\end{proposition}

\begin{proof}
We count dimensions first on an irreducible representation and then use mixed derivatives to combine the estimates.
Write $B_j=\binom{j+2}{2}$.
For $d=0$, the space is the constant line, so assume $d>0$.
For $0\le j\le d$, let $\mathcal F_j$ be the space of degree-$j$ parts of members of $\mathcal F$ of degree at most $j$.
The graded space $\bigoplus_j\mathcal F_j$ has dimension $\dim\mathcal F$ by the degree filtration and is stable under $\SLtwo$.
It is closed under differentiation.
Indeed, $\mathcal F$ is closed under derivatives by interpolation in the translation parameter, and differentiating a leading form gives either zero or the leading form of the derivative.

\emph{The standard and adjoint representations.}
First suppose $V=V_p$ is irreducible.
For $p=1$, irreducibility gives all binary forms of degree $d$ in $\mathcal F_d$.
Their derivatives fill the lower degrees, giving $\sum_{j=0}^d(j+1)=B_d$ dimensions.

For $p=2$, write $V_2$ as the symmetric matrices with entries $x,y,y,z$ and invariant determinant $q=xz-y^2$.
For $2b+h=d$, the form $q^b x^h$ is a highest weight vector of weight $2h$ for a suitable choice of triangular subgroup.
The resulting irreducible spans have distinct highest weights and their dimensions $2h+1$ sum to $B_d$, the dimension of all ternary forms of degree $d$.
Thus $\mathcal F_d$ contains one of these spans.

When $b>0$, differentiation in $z$ takes $q^b x^h$ to $bq^{b-1}x^{h+1}$.
When $h>0$, the linear coefficient in $t$ of $q^b(x+2ty+t^2z)^h$ gives $q^b x^{h-1}y$ up to a nonzero scalar, by unipotent substitution.
Then
\[
 \partial_x(q^b x^h)+\tfrac12\partial_y(q^b x^{h-1}y)
 =(h+b+\tfrac12)q^b x^{h-1}.
\]
Thus the graded space $\bigoplus_j\mathcal F_j$ contains the spans of $q^j x^k$ for $0\le j\le b$ and $0\le k\le h+b-j$.
They differ in degree or highest weight.
Summing $2k+1$ first over $k$ gives
\[
 \dim\mathcal F-B_d\ \ge\
 \sum_{i=1}^{b+1}(h+i)^2-B_{2b+h}
 =\frac{b(b+1)(2b-5)}6
 +(b^2+b+\tfrac12)h+(b+\tfrac12)h^2.
\]
Only $h=0$ and $b\in\{1,2\}$ give a negative value, namely $-1$.
Thus if $\dim\mathcal F<B_d$, the only possible top summand is the line spanned by $q^{d/2}$.
The spans of all derivatives, including order zero, of $q$ and $q^2$ attain dimensions $5$ and $14$.
Indeed, in degree $j$, the dimensions are at most $\min(B_j,B_{d-j})$ by counting forms and differential operators.
These upper bounds sum to the lower bounds just proved.
Gesmundo and Landsberg \cite[Theorem~2.2 and Remark~2.3]{GL} give the general count for powers of nondegenerate quadratics and credit Reznick \cite[Theorem~8.15]{Rez}.
For a power of a sum of squares, his formulas (1.31) and (8.16) express the middle derivative pairing as a positive multiple of integration of products over the real unit sphere.

\emph{Higher symmetric powers.}
Let $p\ge3$.
Let $e_1,e_2$ be the standard basis of $\C^2$.
Use a basis of pure powers in $V_p$, for instance $(e_1+t e_2)^p$ for $p+1$ distinct values of $t$, by the Vandermonde determinant, and write polynomials in the dual coordinates.
Choose a nonzero form in $\mathcal F_d$, let its largest monomial in lexicographic order have exponent $\alpha$, and let $r$ be the largest entry of $\alpha$.
Each divisor of this monomial is the leading monomial of a partial derivative, since subtracting a fixed multi-index preserves the order on surviving terms.
Thus $\dim\mathcal F_j$ is at least the number of divisors of degree $j$.
This is the extremal term argument of Garcia-Marco, Koiran, Pecatte and Thomass\'e \cite[Theorem~1 and following remark, p.~37:4]{GKPT}.
For $j\le r$, one can leave a pure power of one variable, so some derivative is nonzero on the corresponding basis vector.
Restriction along the map $\C^2\to V_p$ given by $w\mapsto w^p$ therefore has nonzero image in the irreducible space of binary forms of degree $pj$.
Equivariance gives $\dim\mathcal F_j\ge pj+1$.

If $2r\ge d$, for $j>r$ there are at least $d-j+1$ divisors of degree $j$.
To see this, delete $d-j$ factors, taking any number from $0$ to $d-j$ from a variable of exponent $r$ and the rest from the other variables.
Therefore
\[
 \dim\mathcal F\ge\sum_{j=0}^r(3j+1)+\sum_{j=r+1}^d(d-j+1)
 =B_d+(r+1)(2r-d).
\]
If $2r=d-1$, complementation pairs divisors of degrees at most $r$ with those of degrees greater than $r$.
Their total number is at least $2(r+1)^2$.
Indeed, moving an amount $t>0$ from an entry $a$ to an entry $b\ge a$ decreases $(1+a)(1+b)$ by $t(b-a+t)$.
Repeating until at most one entry is strictly between $0$ and $r$ minimizes $\prod_i(1+\alpha_i)$ at $(r,r,1)$.
Hence
\[
 \dim\mathcal F\ge\sum_{j=0}^r(pj+1)+(r+1)^2
 =B_{2r+1}+\tfrac12(r+1)((p-2)r-2).
\]
The only loss occurs for $p=3$ and $r=1$.
Then $d=3$ and the divisor count gives just one dimension in degree three.
In fact, $\dim\mathcal F_3\ge2$ since $-I$ acts there by $-1$ and $\SLtwo$ has no nontrivial characters.

Finally, suppose $2r\le d-2$.
For $d\ge6$, apply the same minimization to real entries bounded by $c=(d-2)/2$.
The triple $(c,c,2)$ gives at least $3d^2/4$ divisors, which suffices for $d\ge7$.
For $d=6$, equality in the count of $27$ requires $(2,2,2)$ up to order and zeros.
This counts three linear terms, whereas $\dim\mathcal F_1\ge4$.
For $d=4,5$, all exponents are at most one and $2^d\ge B_d$.
No smaller $d$ occurs in this case.

\emph{Several irreducible summands.}
Choose a decomposition into irreducibles, allowing repeated copies.
Filter each degree further by lexicographic order on the multidegrees in these summands.
The leading-component space has the same dimension and remains stable under $\SLtwo$ and derivatives, since a coordinate derivative subtracts the same unit vector from surviving multidegrees.
Choose a nonzero multidegree component of total degree $d$ and retain the whole component together with the span of all its derivatives.
This space is $\SLtwo$-stable by the chain rule and translation-stable by Taylor expansion.
Write $(a_1,\ldots,a_s)$ for the selected multidegree, omitting zero entries.
Every componentwise smaller multidegree occurs by differentiating a monomial with nonzero coefficient, since distinct surviving terms remain distinct.
If $s=1$ the preceding argument applies.
Otherwise, the components on each axis obey the single-summand bound, and each pair of axes contributes at least $a_i a_j$ dimensions in multidegrees positive precisely on that pair.
Counting the constant once, the sum before deficits is
\[
 1+\sum_i(B_{a_i}-1)+\sum_{i<j}a_i a_j=B_d.
\]
If axis $i$ contributes less than $B_{a_i}$ including its constant, it is $V_2$ with $a_i=2$ or $4$ and top line spanned by $q^{a_i/2}$.
Differentiating away the other variables extracts coefficients on this line.
Thus every retained top form factors as $q^{a_i/2}$ times a form in the other variables.
For each other axis, differentiate the latter factor to a nonzero linear form on that axis.
The derivatives of $q^{a_i/2}$ down to degree one span $V_2^*$ by irreducibility, giving at least three dimensions in bidegree $(1,1)$ per pair with $i$.
Thus we gain at least $2(s-1)\ge s$ dimensions, enough for a deficit of one per axis.

The space of polynomials of degree at most $d$ on $V_1$ attains the bound outside degrees two and four.
In those degrees, the derivative spans of $q$ and $q^2$ attain it.
These spans are stable under the linear group by the chain rule and under translations by Taylor expansion.
\end{proof}

\begin{proof}[Proof of \cref{thm:degree}]
The components of a nonzero equivariant map span a nonzero finite-dimensional $\Gamma$-stable space.
By \cref{thm:stability}, this is a $G_V$-stable space of polynomials.
\Cref{prop:dimension} gives the bound because the component span has dimension at most $m$.
Conversely, evaluation maps $V$ into the dual of any stable polynomial space, equivariantly for the dual of the action by $P\mapsto P\circ g^{-1}$.
Its degree is the largest degree in that space, and the equality examples in \cref{prop:dimension} attain the bound for $\Gamma=G_V$.
\end{proof}

\end{document}